\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\DeclareMathOperator{\ex}{ex}
\DeclareMathOperator{\Var}{Var}
\newcommand{\E}{\mathbb E}
\newcommand{\N}{\mathbb N}
\newcommand{\coeff}[2]{[#1^{#2}]}
\newcommand{\join}[1]{J_h(#1)}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ee}{\mathrm{e}}

\title{Counting disjoint stars in graphs excluding an even path}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Fix integers \(h\ge 2\) and \(d\ge h+1\).
We determine the maximum number of copies of \((h+1)K_{1,d}\) in an
\(n\)-vertex graph containing no path on \(2h+2\) vertices, for all
sufficiently large \(n\). Every extremal graph has exactly two components,
each the join of an \(h\)-clique and an independent set. We give an exact
rule with at most two candidates for the order of the smaller component.
Except when \((h,d)=(2,3)\), the two orders differ by a positive constant
times \(n\), up to a bounded error. For three claws in a \(P_6\)-free graph,
the unordered pair of orders is unique. Their difference is the nearest
integer of the same parity as \(n\) to \(\sqrt{5n-59}\), with ties rounded
up. The proof uses common neighborhoods to identify the components that
can support many disjoint stars and a coefficient inequality to combine
all but two of them.
\end{abstract}

\section{Introduction}

For graphs \(B\) and \(F\), let \(\ex(n,B,F)\) denote the maximum of
\(N(B,G)\) over all \(n\)-vertex \(F\)-free graphs \(G\). Here \(N(B,G)\)
counts unlabelled subgraphs isomorphic to \(B\). Their edges are specified,
and additional edges of \(G\) on the same vertices are allowed.
All graphs are finite, simple and undirected. We write \(P_\ell\) for the
path on \(\ell\) vertices and \(jB\) for the disjoint union of \(j\) copies
of \(B\).

Consider the problem of counting stars when a long path is forbidden.
For \(s\ge h\), put
\[
  \join{s}=K_h\vee\overline{K}_{s-h},
\]
where the join adds every edge between the two parts.
For fixed \(h\ge2\) and \(d\ge h+1\), the graph \(\join{n}\) maximizes
the number of copies of \(K_{1,d}\) under \(P_{2h+2}\)-exclusion for
all sufficiently large \(n\), by a theorem of Gy\H{o}ri, Salia, Tompkins
and Zamora~\cite{GSTZ}. Their paths are indexed by the number of edges,
so the relevant index there is \(2h+1\). Huang and Qian~\cite{HQ}
determined the corresponding single-star extremal numbers for forbidden
linear forests.

The requirement that several stars be vertex-disjoint introduces a
threshold. Every vertex outside the clique of \(\join{n}\) has degree
\(h<d\), so all centers must belong to the clique. Thus \(\join{n}\)
contains many copies of \(hK_{1,d}\) and no copy of \((h+1)K_{1,d}\).
For example, Kittipassorn and Tulabadee~\cite[Theorem~3]{KT} showed
that \(K_{2,n-2}\) is extremal for two disjoint copies of \(K_{1,d}\)
in a \(P_6\)-free graph when \(d\ge5\). Their star parameter is the
order \(d+1\). We consider the first number of stars exceeding the
capacity of the clique. Already for \(P_6\), the third star changes
the component structure of every extremal graph.

This question belongs to the generalized Tur\'an framework studied
by Alon and Shikhelman~\cite{AS}. Letzter~\cite{Letzter} proved that
for every fixed forbidden tree and every fixed graph being counted,
the extremal number has order \(n^r\) for an integer \(r\) whenever
it is nonzero for some \(n\). Related problems include counting
matchings under path exclusion~\cite{Gerbner} and forbidding several
disjoint copies of a graph~\cite{GMV}. In our setting an elementary
degree bound and a construction with two components give the order
of magnitude. We determine both the exact value and the equality cases.

\subsection{Results}

Throughout the paper, fix integers \(h\ge2\) and \(d\ge h+1\), and put
\[
  k=h+1,\qquad D=dk,\qquad S=K_{1,d},\qquad H=kS.
\]
Write \((u)_m=\prod_{a=0}^{m-1}(u-a)\), with \((u)_0=1\), and use
square brackets for coefficient extraction. Define the polynomials
\begin{equation}\label{eq:count}
 F_s(z)=\sum_{j=0}^h\binom hj(s-j)_{dj}z^j,\qquad
 Q_n(s)=\coeff{z}{k}F_s(z)F_{n-s}(z).
\end{equation}

\begin{theorem}\label{thm:structure}
For all sufficiently large \(n\) depending on \(h,d\),
\begin{align*}
 \ex(n,H,P_{2h+2})
 &=\max_{h\le s\le n-h}N\bigl(H,\join{s}\sqcup\join{n-s}\bigr)\\
 &=\frac{1}{(d!)^k}\max_{h\le s\le n-h} Q_n(s),
\end{align*}
where both maxima are over integers. The extremal graphs are precisely
the disjoint unions \(\join{s}\sqcup\join{n-s}\) with \(s\) attaining
the maximum.
\end{theorem}

To specify all maximizing orders, regard \(Q_n(s)\) as a polynomial
in both variables. Write \(c_i=\binom hi\binom h{i-1}\) and put
\begin{equation}\label{eq:leading}
 \begin{aligned}
 f(x)&=\coeff{v}{D}Q_v(vx)
     =\sum_{i=1}^{h} c_i x^{di}(1-x)^{d(k-i)},\\
 g(x)&=\coeff{v}{D-1}Q_v(vx).
 \end{aligned}
\end{equation}
By symmetry it suffices to find the smaller order \(s\le n/2\).

\begin{theorem}\label{thm:orders}
For all sufficiently large \(n\), the set of maximizing smaller orders
is obtained by comparing \(Q_n\) at \(\lfloor u_n\rfloor\) and
\(\lceil u_n\rceil\), retaining both in case of equality. The real
number \(u_n\) is specified as follows.
\begin{enumerate}
\item[(i)] If \((h,d)\ne(2,3)\), then \(f\) has a unique maximizer
\(\alpha\) on \([0,1/2]\), and \(f''(\alpha)<0\). The point \(\alpha\)
is the unique zero of \(f'\) in
\[
 \begin{cases}
 (1/k,1/2) &\text{if }k=3,4,\\
 (1/k,3/(2k)) &\text{if }k\ge5.
 \end{cases}
\]
There is a unique real zero \(u_n\) of \(Q_n'\) closest to \(n\alpha\),
and
\[
 u_n=n\alpha-\frac{g'(\alpha)}{f''(\alpha)}+O(n^{-1}).
\]
\item[(ii)] If \((h,d)=(2,3)\), let \(u_n\) be the largest real zero
of \(Q_n'\) strictly below \(n/2\). Then
\[
 (n-2u_n)^2=5n-58+O(n^{-1}).
\]
The maximizing unordered split is unique. Its imbalance \(\lvert n-2s\rvert\)
is the nearest integer of parity \(n\) to \(\sqrt{5n-59}\), choosing
the larger integer in case of a tie. In particular,
\(\lvert n-2s\rvert=\sqrt{5n}+O(1)\).
\end{enumerate}
\end{theorem}

\subsection{Outline of the proof}

The main difficulty is to force two large components. We first identify
components that admit a vertex cover of size \(h\). A cycle of length
\(h\) in an auxiliary graph of common neighborhoods certifies such a
cover. In Section~\ref{sec:uncovered} we bound the number of packings
of each size up to \(k\) in the remaining components. For \(k\) stars
we need a strict bound on
the scale of the contribution from placing one star in one join and
\(h\) in another. We obtain it by bounding the product of the \(k\)
largest normalized degrees and then summing over all choices of centers.

For components with a cover, we compare the leading coefficients
before and after merging two joins. A merger can lose packings of
\(k\) stars contained in the two joins. In the presence of a third
join of sufficient order, the gain from packings using that join
exceeds the loss. This yields concentration on two components, after
which a direct count absorbs every remaining vertex.

The last part of the proof concerns the split between the two joins.
The leading polynomial \(f\) usually has a nondegenerate maximum on
the smaller half of the interval. For three claws its first decrease
from the balanced split is of fourth order. In that case we work with
the square of the imbalance and compare consecutive admissible values
exactly.

\section{Counting stars and finding vertex covers}

For \(j\ge1\) set \(T_j(G)=(d!)^jN(jS,G)\), and let \(T_0(G)=1\).
Thus the leaves of each star are ordered and the stars themselves
are unordered. Since a star is connected,
\begin{equation}\label{eq:conv}
 T_j(G_1\sqcup G_2)=\sum_{i=0}^j T_i(G_1)T_{j-i}(G_2).
\end{equation}
In \(\join{s}\) we may choose \(j\) centers from the clique and, in a
fixed order of these centers, assign them disjoint ordered lists of
\(d\) leaves from the remaining \(s-j\) vertices. Hence
\[
 T_j(\join{s})=\coeff{z}{j}F_s(z),
 \qquad T_k(\join{s}\sqcup\join{n-s})=Q_n(s).
\]
For \(j\le h\) the falling factorial vanishes if there are too few
vertices for the leaves. A path in \(\join{s}\) uses at most \(h\)
clique vertices and at most one more independent vertex than clique
vertices. Thus every disjoint union of these joins is \(P_{2h+2}\)-free.

For a nonnegative summable sequence \(w\), write
\[
 e_j(w)=\sum_{i_1<\cdots<i_j}w_{i_1}\cdots w_{i_j},
 \qquad e_0(w)=1.
\]
Allowing arbitrary neighbor choices with repetition at each of the
chosen centers gives
\begin{equation}\label{eq:degrees}
 T_j(G)\le e_j\bigl((\deg_G v)^d:v\in V(G)\bigr).
\end{equation}
In every nonempty subgraph of a \(P_{2h+2}\)-free graph, an endpoint
of a longest path has degree at most \(2h\), since all its neighbors
lie on the path. Deleting such vertices successively gives
\(\sum_v\deg_G v\le4h|V(G)|\). Consequently
\(\sum_v(\deg_G v)^d\le4h|V(G)|^d\), and \(j!e_j(w)\le(\sum_i w_i)^j\)
yields
\begin{equation}\label{eq:crude}
 T_j(G)=O\bigl(|V(G)|^{dj}\bigr)\qquad(1\le j\le k).
\end{equation}
All implicit constants may depend on \(h,d\).

Call a component of order \(s\) \emph{covered} if \(s\ge h\) and it
has a vertex cover of size \(h\). Equivalently, it is a spanning
subgraph of \(\join{s}\). Completing a covered component to this join
preserves path exclusion and never decreases any of the counts.

Let \(A(G)\) be the graph on \(V(G)\) in which two vertices are adjacent
when they have at least \(2h+2\) common neighbors in \(G\). For \(h=2\)
we interpret an \(h\)-cycle in this auxiliary graph as a single edge.

\begin{lemma}\label{lem:cycle}
If \(G\) is \(P_{2h+2}\)-free, the vertices of any \(h\)-cycle in
\(A(G)\) form a vertex cover of their component in \(G\).
\end{lemma}

\begin{proof}
The vertices of the cycle lie in one component of \(G\) since
consecutive vertices have a common neighbor. Let \(C\) be their set.
If the component has an edge outside \(C\), the component of \(G-C\)
containing that edge has a vertex \(y\) adjacent to some \(c\in C\).
It also contains a neighbor \(w\) of \(y\).

Order \(C\) along the cycle as \(c_1,\ldots,c_h=c\). Insert a common
neighbor between each consecutive pair and prepend a neighbor of
\(c_1\) chosen from the common neighbors of \(c_1,c_2\). Choose these
\(h\) vertices greedily outside \(C\cup\{y,w\}\), avoiding earlier
choices. Each step excludes at most \(2h+1\) of at least \(2h+2\)
candidates. Appending \(y,w\) now gives a path on \(2h+2\) vertices,
a contradiction.
\end{proof}

\section{Bounds for uncovered components}\label{sec:uncovered}

Put
\[
 L=\max_{0\le x\le1}x(1-x)^h=\frac{h^h}{k^k}.
\]
The term \(i=1\) in \eqref{eq:leading} gives \(f(1/k)\ge hL^d\).
The factor \(h\) here will allow us to compare an arbitrary collection
of uncovered components with a single additional join.

\begin{proposition}\label{prop:uncovered}
There exists \(0<\rho<1\), depending only on \(h,d\), such that every
\(m\)-vertex \(P_{2h+2}\)-free graph \(R\) with no covered component
satisfies, as \(m\to\infty\),
\begin{align}
 m^{-dj}T_j(R)&\le (1-1/h)\binom hj+o(1)
      &&(1\le j\le h),\label{eq:lowercounts}\\
 m^{-D}T_k(R)&\le \rho L^d+o(1).\label{eq:uppercount}
\end{align}
\end{proposition}

\subsection{Limits of degree sequences}

Take any sequence of such graphs with \(m\to\infty\). Index the vertices
in nonincreasing order of degree, divide their degrees by \(m\), and
pad the resulting sequence \(y_1,y_2,\ldots\) with zeros. By a diagonal
subsequence, we may suppose that \(y_i\to x_i\) for each \(i\) and that
each fixed pair of indices has eventually constant adjacency in \(A(R)\).
Write \(A\) for the resulting graph on \(\N\). By Lemma~\ref{lem:cycle}
it contains no \(h\)-cycle. We claim that
\begin{equation}\label{eq:limits}
 1\ge x_1\ge x_2\ge\cdots\ge0,\qquad
 \sum_i x_i\le h-1,\qquad
 \sum_{i\in I}x_i\le1\quad(I\text{ independent in }A).
\end{equation}

Indeed, any \(h\) vertices of \(R\) have at most \(2h+1\) common
neighbors, since otherwise they would form a clique in \(A(R)\).
For fixed \(p\ge h\), at most \((2h+1)\binom ph\) vertices see at least
\(h\) of the first \(p\) vertices. Counting incidences gives
\[
 m\sum_{i=1}^p y_i\le (h-1)m+p(2h+1)\binom ph.
\]
Letting \(m\to\infty\) and then \(p\to\infty\) proves the total sum
bound. For a finite independent set \(I\) of \(A\), the corresponding
neighborhoods in \(R\) eventually intersect pairwise in at most \(2h+1\)
vertices. Thus the sum of their sizes is at most
\(m+(2h+1)\binom{|I|}{2}\). Taking limits and then finite truncations
proves the last assertion of \eqref{eq:limits}. In particular,
\begin{equation}\label{eq:pair}
 x_i+x_j>1,\quad i\ne j\qquad\Longrightarrow\qquad ij\in E(A).
\end{equation}

Since \(\sum_i y_i\le4h\), we have \(y_{p+1}\le4h/(p+1)\) and
\[
 \sum_{i>p}y_i^d\le4h\left(\frac{4h}{p+1}\right)^{d-1}.
\]
Marking one index beyond \(p\) bounds the contribution of all terms
of \(e_j((y_i^d)_i)\) involving such an index by the right side times
\((4h)^{j-1}\). The same estimate holds for the limit sequence. Hence
\[
 \limsup_{m\to\infty}m^{-dj}T_j(R)
 \le\lim_{m\to\infty}e_j((y_i^d)_i)=e_j((x_i^d)_i)
\]
along this subsequence, by \eqref{eq:degrees}. It therefore suffices to
prove the proposed bounds for every such limit. Any violation by a
fixed positive amount would persist on a subsequence.

\subsection{At most \texorpdfstring{\(h\)}{h} stars}

For \(1\le j\le h\), numbers \(x_i\in[0,1]\) of sum at most \(B\),
where \(B\ge j\) is real, satisfy
\begin{equation}\label{eq:budget}
 e_j((x_i^d)_i)\le\frac{\sum_i x_i}{j}\binom{B-1}{j-1}\le\binom Bj,
 \qquad \binom Bj=\frac{(B)_j}{j!}.
\end{equation}
We prove this for finite lists by induction. For \(j=1\) use
\(x_i^d\le x_i\). For \(j>1\), mark one of the \(j\) indices and apply
the second bound at \(j-1\) with budget \(B-x_i\) to obtain
\[
 j e_j((x_i^d)_i)\le \sum_i x_i^d\binom{B-x_i}{j-1}.
\]
The function \(t^{d-1}\binom{B-t}{j-1}\) is nondecreasing on \((0,1]\),
since its logarithmic derivative is
\[
 \frac{d-1}{t}-\sum_{a=0}^{j-2}\frac{1}{B-t-a}
 \ge d-1-(j-1)\ge0.
\]
Bounding this function by its value at \(1\) gives \eqref{eq:budget},
which extends to infinite lists by truncation. Taking \(B=h\) and
using \(\sum_i x_i\le h-1\) proves \eqref{eq:lowercounts}.

\subsection{The product of the largest degrees}

For \(k\) stars, we first bound the largest product
\(P=x_1\cdots x_k\). If \(k=3,4\), the arithmetic--geometric mean
inequality and \eqref{eq:limits} give
\[
 P\le\left(\frac{k-2}{k}\right)^k.
\]
For \(k\ge5\), there is an index \(i\) such that
\begin{equation}\label{eq:missing}
 2\le i\le\lfloor k/2\rfloor,\qquad x_i+x_{k+1-i}\le1.
\end{equation}
Otherwise, order the first \(h\) indices by taking alternately the
smallest and largest unused index, starting with
\[
 1,h,2,h-1,3,h-2,\ldots .
\]
For every triple \(i-1,h+2-i,i\) appearing in these alternating
positions, the last two indices have sum of coordinates greater than
\(1\), and so do the first two. Thus both edges lie in \(A\)
by \eqref{eq:pair}. If \(h=2r\), the final step from \(r\) to \(r+1\)
also gives an edge, since \(x_r+x_{r+2}>1\). In both parities the
last index is adjacent to \(1\), since \(x_1+x_h\ge x_2+x_h>1\).
This gives an \(h\)-cycle in \(A\), proving \eqref{eq:missing}.

Fix such an \(i\) and put \(t=x_{k+1-i}\le1/2\). The factors from
index \(i\) to index \(k-i\) are at most \(1-t\), the last \(i\) are
at most \(t\), and the rest are at most \(1\). Hence
\begin{equation}\label{eq:product}
 \begin{aligned}
 P&\le B_i=\max_{0\le t\le1/2} t^i(1-t)^{k+1-2i}
      =t_i^i(1-t_i)^{k+1-2i},\\
 t_i&=\min\left\{\frac12,\frac{i}{k+1-i}\right\}.
 \end{aligned}
\end{equation}

For \(k=6\) and \(i=3\) we improve the bound to \(P\le1/32\).
Here \(x_3+x_4\le1\). If \(x_2+x_6\le1\), then
\(x_2x_6\le1/4\), \(x_3x_4\le1/4\) and \(x_5\le x_4\le1/2\), as
required. Otherwise \(1,2\) are each adjacent in \(A\) to all of
\(3,4,5,6\). An edge \(ab\) among those four vertices would give the
\(5\)-cycle \(1,a,b,2,c,1\) for any third vertex \(c\) among them.
Thus the four vertices are independent, and their coordinates have
sum at most \(1\) by \eqref{eq:limits}. Their product is at most \(1/256\).

\subsection{Summing the products}

We finish the proof of Proposition~\ref{prop:uncovered}. First let
\(3\le k\le12\). Denote by \(M\) the preceding bound for \(P\), taking
the maximum over the possible \(i\) in \eqref{eq:product} when \(k\ge5\)
and using the improvement for \((k,i)=(6,3)\). We claim that
\begin{equation}\label{eq:squares}
 \begin{aligned}
 e_k((x_i^d)_i)&\le M^{d-2} e_k((x_i^2)_i)\le M^{d-2} A_k,\\
 A_k&=\max_{\substack{k\le m\le 2k\\m\in\mathbb Z}}
       \binom mk\left(\frac{k-2}{m}\right)^{2k}.
 \end{aligned}
\end{equation}
The first inequality follows term by term. For the second, truncate
the list and maximize the symmetric sum of squares over all nonnegative
vectors of that length with the same sum of coordinates. Among the
maximizers on this compact simplex, choose one of minimum support.
For two positive entries of sum \(b\) and product \(p\), the objective
has the form
\[
 U+V(b^2-2p)+Wp^2,\qquad V,W\ge0,
\]
with \(U,V,W\) determined by the other entries. This is convex for
\(0\le p\le b^2/4\). Unequal positive entries give an interior maximum,
forcing constancy on the interval, in which case taking \(p=0\) reduces
the support. All positive entries must therefore be equal.

If the support has size \(m\ge k\), each positive entry is at most
\((k-2)/m\) by \eqref{eq:limits}. A smaller support gives zero.
For real \(m\ge2k\) the logarithmic derivative of \(\binom mk m^{-2k}\)
is
\[
 \sum_{a=0}^{k-1}\frac{1}{m-a}-\frac{2k}{m}<0.
\]
This gives the range in \eqref{eq:squares}, and taking the truncation
length to infinity proves the claim.

\begin{table}[htbp]
\centering
\caption{Product bounds and the comparison in \eqref{eq:squares}.
The column headed \(m\) gives a maximizing support size for \(A_k\).}
\label{tab:bounds}
\smallskip
\begin{tabular}{rcrr}
\hline
\(k\)&\(M\)&\(m\)&\(\lceil 1000 M^{k-2} A_k/L^k\rceil\)\\
\hline
3 & \(1/27\) & 3 & 16\\
4 & \(1/16\) & 4 & 124\\
5 & \(1/16\) & 5 & 401\\
6 & \(108/3125\) & 7 & 135\\
7 & \(1/32\) & 8 & 177\\
8 & \(1/32\) & 9 & 379\\
9 & \(1/64\) & 10 & 7\\
10 & \(1/64\) & 12 & 10\\
11 & \(1/128\) & 13 & 1\\
12 & \(1/128\) & 14 & 1\\
\hline
\end{tabular}
\end{table}

Table~\ref{tab:bounds} gives the finite comparisons by substitution in
\eqref{eq:product} and \eqref{eq:squares}. For example, the entries for
\(A_k\) can be checked starting at \(m=k\) by multiplying each term
by
\[
 \frac{m+1}{m+1-k}\left(\frac{m}{m+1}\right)^{2k}
\]
to obtain the next. In each row \(M<L\). Since \(d\ge k\), we have
\[
 \frac{e_k((x_i^d)_i)}{L^d}
 \le\left(\frac ML\right)^{d-k}\frac{M^{k-2}A_k}{L^k}<\frac12.
\]

Now let \(k\ge13\). For fixed \(0<t\le1/2\), the logarithm of
\(t^i(1-t)^{k+1-2i}\) is affine in \(i\). Thus the largest \(B_i\)
in \eqref{eq:product} occurs at \(2\) or \(\lfloor k/2\rfloor\).
At the first endpoint,
\[
 B_2=\frac{4}{(k-1)^2}\left(1-\frac{2}{k-1}\right)^{k-3}
 \le\frac{4\ee^{-5/3}}{(k-1)^2}<\frac{4}{5(k-1)^2}.
\]
At the other endpoint \(t_i=1/2\), giving \(B_i\le2^{-k/2-1}\).
Both bounds are less than \(L/5\). Indeed,
\(L>1/(\ee k)\) by \((1+1/h)^h<\ee\), and the two functions
\[
 \frac{4\ee k}{5(k-1)^2},\qquad \frac{\ee k}{2^{k/2+1}}
\]
decrease for \(k\ge13\) and are less than \(1/5\) at \(13\).
Here \(\ee^{5/3}>5\) follows from the first five terms of its series,
and \(\ee<11/4\) follows by bounding the tail starting at degree four
by a geometric series of ratio \(1/5\).

Finally \(e_k((x_i)_i)\le(k-2)^k/k!\le\ee^k\), by the degree \(k\)
term in the series for \(\ee^k\). Using \(P\le L/5\) gives
\[
 \frac{e_k((x_i^d)_i)}{L^d}
 \le \frac{(L/5)^{d-1}\ee^k}{L^d}
 \le \frac{k\ee^{k+1}}{5^{k-1}}<1.
\]
The last bound is less than \(1\) at \(k=13\) using \(\ee<11/4\),
and the ratio of successive bounds is \(\ee(k+1)/(5k)<1\).
This proves \eqref{eq:uppercount} with a constant \(\rho<1\) and
completes the proof of Proposition~\ref{prop:uncovered}.

\section{Reduction to two joins}

For a finite list of nonnegative reals \(a_1,\ldots,a_\ell\), set
\[
 U_a(z)=(1+a^dz)^h,\qquad
 W(a_1,\ldots,a_\ell)=\coeff{z}{k}\prod_{i=1}^{\ell}U_{a_i}(z),
 \qquad C=\max_{0\le x\le1}f(x).
\]
We have \(W(x,1-x)=f(x)\), so \(C\ge hL^d>0\). Since \(f(0)=f(1)=0\),
choosing two joins with proportions tending to a maximizer gives
\(T_k/n^D=C+o(1)\). Conversely, a union of joins of orders \(na_i\)
has \(T_k/n^D\le W(a_1,\ldots,a_\ell)\), by \eqref{eq:conv} and
\((s-j)_{dj}\le s^{dj}\) for integral \(s\ge h\) and \(0\le j\le h\).

\begin{lemma}\label{lem:merge}
For every finite list of nonnegative reals,
\[
 W(a_1,\ldots,a_\ell)\le C\left(\sum_i a_i\right)^D.
\]
If the list contains three entries \(0<u\le v\le w\), replacing
\(u,v\) by \(u+v\) increases \(W\) by at least
\((h^3-2h)u^dv^{dh}\).
\end{lemma}

\begin{proof}
Put \(\Delta_j=\coeff{z}{j}(U_{u+v}-U_uU_v)\). We first show that
\(\Delta_j\ge0\) for \(1\le j\le h\). The pure powers of \(u,v\)
cancel, and the negative terms can occur only at
\(u^{di}v^{d(j-i)}\) with \(1\le i<j\). At these powers use
\[
 \frac{\binom hi\binom h{j-i}}{\binom hj}
 =\binom ji\frac{(h)_{j-i}}{(h-i)_{j-i}}
 \le\binom ji^2,\qquad \binom{dj}{di}\ge\binom ji^d.
\]
Each factor in the falling factorial ratio decreases as \(h\) increases
from \(j\), where the ratio equals \(\binom ji\). The other inequality
counts selections of \(i\) elements from each of \(d\) blocks of size
\(j\). This proves the claimed nonnegativity. Moreover, for \(j=h\),
since \(b^d-b^2\ge b^2\) for \(b\ge2\) and \(d\ge3\), we have
\[
 \Delta_h\ge\sum_{i=1}^{h-1}\binom hi^2 u^{di}v^{d(h-i)}.
\]

The only loss through degree \(k\) is
\[
 -\Delta_k=\sum_{i=1}^h \binom hi\binom h{i-1}u^{di}v^{d(k-i)}.
\]
The remaining factors in the product defining \(W\) have linear
coefficient at least \(hw^d\), so the change in \(W\) is at least
\(hv^d\Delta_h+\Delta_k\). For \(1\le i<h\), the coefficient
\(h\binom hi^2\) from the gain is at least \(\binom hi\binom h{i-1}\),
since \(i/(h-i+1)\le h\). The surplus at \(i=1\) alone is
\((h^3-h)u^dv^{dh}\). Subtracting the last loss
\(hu^{dh}v^d\le hu^dv^{dh}\) gives the stated improvement.

Repeated mergers leave at most two positive entries and preserve
the sum. For two entries the bound follows by homogeneity from the
definition of \(C\), and with fewer entries \(W=0\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:structure}]
Take extremal graphs along an arbitrary sequence of orders \(n\to\infty\).
Complete all covered components to joins, obtaining an extremal graph \(G\).
List the orders of the completed components divided by \(n\) as
\(a_1\ge a_2\ge\cdots\), appending zeros when necessary. Let \(R\)
be the union of the uncovered components and put
\[
 a=\sum_i a_i,\qquad b=1-a=\frac{|V(R)|}{n},\qquad V(z)=\prod_i U_{a_i}(z).
\]
The coefficients of \(V\) through degree \(k\) are uniformly bounded,
since the sum of the weights in its linear factors is
\(h\sum_i a_i^d\le h\).

By \eqref{eq:conv} and Proposition~\ref{prop:uncovered},
\begin{align}
 \frac{T_k(G)}{n^D}
 &\le \coeff{z}{k}V+
       (1-1/h)\coeff{z}{k}\bigl(V(U_b-1)\bigr)
       +\rho L^d b^D+o(1)\notag\\
 &\le C\left(1-\frac1h+\frac{a^D}{h}+\frac{\rho b^D}{h}\right)+o(1).
 \label{eq:global}
\end{align}
Indeed, for \(1\le j\le h\) stars in \(R\), \eqref{eq:lowercounts}
contributes at most \((1-1/h)\binom hj b^{dj}+o(1)\) after scaling.
For \(k\) stars in \(R\) we use \eqref{eq:uppercount}. These estimates
are uniform after scaling by \(n\), since for \(|V(R)|\) below any
fixed threshold we can use \eqref{eq:crude}. The second line applies
Lemma~\ref{lem:merge} to \(VU_b\) and \(V\), with weights \(1-1/h\)
and \(1/h\), and uses \(L^d\le C/h\).

Extremality gives \(T_k(G)/n^D\ge C-o(1)\). Since \(a^D+b^D\le1\)
and \(\rho<1\), \eqref{eq:global} implies \(b=o(1)\). The first line
then gives \(\coeff{z}{k}V=C+o(1)\) by Lemma~\ref{lem:merge}.
It follows that \(a_3=o(1)\), since otherwise merging \(a_3,a_2\)
in the presence of \(a_1\) would give an improvement bounded away
from zero along a subsequence, exceeding the bound \(Ca^D\).
Marking one linear factor from a component of index at least \(3\)
bounds the contribution of all terms using such a component by
\[
 h^{k-1}h\sum_{i\ge3} a_i^d
 \le h^k a_3^{d-1}\sum_{i\ge3}a_i=o(1).
\]
Consequently
\[
 C-o(1)\le W(a_1,a_2)\le C(a_1+a_2)^D.
\]
Thus \(a_1+a_2=1-o(1)\), and \(a_2\) stays bounded away from zero
by continuity and \(W(a_1,0)=0\).

Write \(s=na_1\), \(t=na_2\) and \(q=n-s-t=o(n)\). Suppose that
\(q\ge1\). By \eqref{eq:conv} and \eqref{eq:crude}, the contribution to
\(T_k(G)\) from packings using any of the other components is at most
\[
 O\left(\sum_{j=1}^k q^{dj}n^{d(k-j)}\right)=O(q^d n^{D-d}).
\]
Replace the first join and all the components on the remaining \(q\)
vertices by \(\join{s+q}\), adding those vertices to its independent
set. We keep every packing on the two old joins. New packings with
one star in the enlarged join using exactly one new leaf and \(h\)
stars in the second join contribute
\[
 hdq(s-1)_{d-1}(t-h)_{dh}=\Omega(qn^{D-1})
\]
to \(T_k\). Here the \(h\) choices of the first center and \(d\) choices
of the new leaf's position account for the first two factors. The
ratio of the loss to this gain is \(O((q/n)^{d-1})=o(1)\), contradicting
extremality. Hence \(q=0\) for all sufficiently large orders in the
sequence.

Every edge in either completed join belongs to a star centered at
one of its clique endpoints, and the other join has room for \(h\)
disjoint stars. Any edge added during completion would therefore
have created a new copy of \(H\). Thus the original graph was already
the union of the two joins. Since the sequence was arbitrary, this
proves the structure for all sufficiently large \(n\). The formula
and its equality cases follow from \eqref{eq:count} and \eqref{eq:conv}.
\end{proof}

\section{The maximum of the leading polynomial}\label{sec:leading}

We next prove the assertions about \(f\) in Theorem~\ref{thm:orders}.
By symmetry consider \(0<x\le1/2\), and set \(r=x/(1-x)\). Introduce
a random variable \(I\) on \(\{1,\ldots,h\}\) with
\[
 \Pr(I=i)=\frac{c_i r^{di}}{\sum_{j=1}^h c_jr^{dj}}.
\]
Logarithmic differentiation gives
\begin{equation}\label{eq:log}
 f(x)=(1+r)^{-dk}\sum_{i=1}^{h} c_i r^{di},\qquad
 \frac{\dd\log f}{\dd\log r}=d(\E I-kx).
\end{equation}
In particular \(f'>0\) on \((0,1/k]\), since \(\E I>1\).
We treat \(k=3,4\) directly. For larger \(k\) we first exclude a
neighborhood of \(1/2\) by comparing the summands of \(f\), and then
bound the variance of \(I\) on the remaining interval.

\subsection{Three and four stars}

For \(k=3\), \eqref{eq:log} shows that \(f'(x)\) is a smooth positive
multiple of
\[
 p_d(r)=1-2r+(2-r)r^d
\]
on \(0<r<1\). If \(d=3\), then \(p_3(r)=(1-r)^3(1+r)\), so the unique
maximum on \([0,1/2]\) is at \(1/2\). For \(d>3\) we have
\(p_d(1)=0\), \(p_d'(1)=d-3>0\), and
\[
 p_d''(r)=d r^{d-2}\bigl(2(d-1)-(d+1)r\bigr)>0
 \qquad(0<r<1).
\]
Since \(p_d(1/2)>0\) and \(p_d\) is negative immediately to the left
of \(1\), strict convexity gives exactly one zero in \((1/2,1)\),
with negative derivative there. As \(r\) increases with \(x\), this
gives the claimed maximum \(\alpha\in(1/3,1/2)\) with \(f''(\alpha)<0\).

For \(k=4\), \(f'(x)\) is a smooth positive multiple of
\[
 p_d(r)=1-3r+6(1-r)r^d+(3-r)r^{2d}.
\]
For \(0<r\le2/5\),
\[
 p_d'(r)\le -3+6d r^{d-1}+6d r^{2d-1}
 \le -3+24(2/5)^3+24(2/5)^7<0,
\]
because the two positive terms decrease with \(d\ge4\), as seen by
taking successive ratios. For \(2/5\le r<1\), \(p_d(r)\le p_4(r)<0\).
Indeed,
\[
 \frac{p_4(r)}{1-r}=
 (1-2r-2r^2)-2r^3(1-r)^2-2r^6-2r^7+r^8<0.
\]
The first parenthesis is negative on this interval, as is the sum
of the last three terms. Since \(p_d(1/3)>0\), there is a unique zero
in \((1/3,1)\) with negative derivative. This proves the assertion
for \(k=4\).

\subsection{Five or more stars}

Suppose \(k\ge5\). We first show that
\begin{equation}\label{eq:exclude}
 f(x)<hL^d\le f(1/k)\qquad\left(\frac{3}{2k}\le x\le\frac12\right).
\end{equation}
Since \(x(1-x)^h\) decreases after \(1/k\), the \(i=1\) term in
\eqref{eq:leading}, divided by \(hL^d\), is at most
\[
 \left(\frac32\left(1-\frac{1}{2h}\right)^h\right)^d
 \le\left(\frac32\ee^{-1/2}\right)^5<\frac23,
\]
where the last inequality follows from \(\ee>27/10\). For \(i\ge2\),
\begin{align*}
 x^i(1-x)^{k-i}
 &\le x^2(1-x)^{k-2}
 \le (2/k)^2(1-2/k)^{k-2}=L R_h,\\
 R_h&=\frac{4(h-1)^{h-1}}{h^h}.
\end{align*}
Here \(R_h\) decreases with \(h\), since the derivative of its logarithm
is \(\log(1-1/h)\), and \(R_4=27/64<1\).
Using \(\sum_i c_i=\binom{2h}{h+1}\) and \(d\ge h+1\), we bound
the remaining terms together, divided by \(hL^d\), by
\begin{equation}\label{eq:rest}
 \frac1h\binom{2h}{h+1}R_h^{h+1}<\frac15.
\end{equation}
For \(h=4,5,6\), direct substitution gives upper bounds \(188/1000\),
\(53/1000\) and \(14/1000\), respectively. The ratio of successive
prefactors \(\binom{2h}{h+1}/h\) is \(2(2h+1)/(h+2)<4\). For \(h\ge6\)
we have \(R_{h+1}\le R_7<1/4\), so the left side of \eqref{eq:rest}
decreases. This proves \eqref{eq:exclude}.

It remains to show that \(f'\) has a single simple zero between
\(1/k\) and \(3/(2k)\). Put \(A=\E I-kx\). Differentiating the finite
sums in \eqref{eq:log}, and using \(\dd x/\dd\log r=x(1-x)\), gives
\begin{equation}\label{eq:variance}
 \frac{\dd A}{\dd\log r}=d\Var(I)-kx(1-x).
\end{equation}
Throughout this interval, the successive probability ratios satisfy
\[
 \frac{\Pr(I=i+1)}{\Pr(I=i)}
 =\frac{(h-i)(h-i+1)}{i(i+1)}r^d
 \le\lambda:=\frac{(k-1)(k-2)}{2}\left(\frac3{2k-3}\right)^d.
\]
For fixed \(k\), both \(\lambda\) and \(d\lambda\) decrease with \(d\),
since \((1+1/d)3/(2k-3)<1\). Along \(d=k\) the successive ratio
for \(d\lambda\) is
\[
 \frac{3(k+1)}{(k-2)(2k-1)}
 \left(\frac{2k-3}{2k-1}\right)^k<1,
\]
and that for \(\lambda\) is smaller. Hence \(\lambda\le\lambda_0\)
and \(d\lambda\le5\lambda_0\), where \(\lambda_0=6(3/7)^5\).
Using \(\Pr(I=1+j)\le\lambda^j\) and the geometric series, we get
\begin{align*}
 d\Var(I)&\le d\,\E (I-1)^2
 \le d\sum_{j\ge1}j^2\lambda^j
 =\frac{d\lambda(1+\lambda)}{(1-\lambda)^3}\\
 &\le\frac{5\lambda_0(1+\lambda_0)}{(1-\lambda_0)^3}
 <\frac{619}{1000}<\frac45\le kx(1-x).
\end{align*}
The last inequality uses \(1/k\le x\le1/2\) and \(k\ge5\).
Thus \(A\) decreases strictly by \eqref{eq:variance}. It starts
positive and must become negative by \eqref{eq:exclude} and
\eqref{eq:log}. Its unique zero gives the unique maximum \(\alpha\)
on the smaller half of the interval. At this zero,
\[
 f''(\alpha)=\frac{d f(\alpha)}{\alpha^2(1-\alpha)^2}
 \left.\frac{\dd A}{\dd\log r}\right|_{x=\alpha}<0.
\]

\section{The optimal integer split}

\subsection{Localization and the nondegenerate case}

Write \(q_n(x)=n^{-D}Q_n(nx)\). Each summand of \(Q_n(nx)\) is a
constant times a product of \(D\) linear factors in \(n\), whose
coefficients are polynomials in \(x\). Thus
\begin{equation}\label{eq:expansion}
 q_n=f+n^{-1}g+O(n^{-2})\qquad\text{in }C^2[0,1].
\end{equation}
Indeed, every remaining power of \(1/n\) multiplies a fixed polynomial.
For an explicit expression for the correction, let
\[
 \beta_j=\sum_{a=0}^{dj-1}(j+a)=\frac{dj(2j+dj-1)}{2}.
\]
The coefficient of \(s^{dj-1}\) in \((s-j)_{dj}\) is \(-\beta_j\).
Taking this term from one of the two falling factorials at a time
and using symmetry gives
\[
 g(x)=-\sum_{i=1}^h c_i\beta_i
 \bigl(x^{di-1}(1-x)^{d(k-i)}+(1-x)^{di-1}x^{d(k-i)}\bigr).
\]

Let \(\alpha\) denote the unique maximum point of \(f\) on \([0,1/2]\)
from Section~\ref{sec:leading}, including \(\alpha=1/2\) for three claws.
Every maximizer of \(q_n\) on this interval, and every maximizer on
the grid
\[
 \{s/n:s\in\mathbb Z,\ h\le s\le n/2\},
\]
converges to \(\alpha\). Outside any neighborhood of \(\alpha\), compactness
gives a strict gap below \(f(\alpha)\), whereas \(\lfloor n\alpha\rfloor/n\)
is eventually feasible and its value under \(q_n\) tends to \(f(\alpha)\).

Suppose first that \((h,d)\ne(2,3)\). Choose a closed interval centered
at \(\alpha\) inside \((0,1/2)\) on which \(f''\le-2c<0\). By
\eqref{eq:expansion}, eventually \(q_n''\le-c\) there and \(q_n'\)
is positive at the left endpoint and negative at the right endpoint.
Its unique zero \(x_n\) in the interval satisfies
\[
 |x_n-\alpha|\le |q_n'(\alpha)|/c=O(n^{-1}).
\]
Thus \(u_n=nx_n\) is the unique real zero of \(Q_n'\) closest to
\(n\alpha\) for large \(n\). Taylor expansion at \(\alpha\) gives
\[
 0=q_n'(x_n)=f''(\alpha)(x_n-\alpha)+n^{-1}g'(\alpha)+O(n^{-2}),
\]
which proves the stated shift. Both grid points adjacent to \(x_n\)
are in the interval for large \(n\). Strict increase to the left of
\(x_n\) and strict decrease to the right exclude all other grid points
there, and localization excludes those outside. This proves
Theorem~\ref{thm:orders}(i).

\subsection{Three claws and the square of the imbalance}

Let \(h=2\) and \(d=3\). To see the degeneracy at the balanced split,
put \(y=x(1-x)\). Then \(f(x)=2y^3(1-3y)\), so
\[
 f(1/2)-f(x)=\frac34(x-1/2)^4+O\bigl((x-1/2)^6\bigr).
\]
The term of order \(1/n\) in \eqref{eq:expansion} now affects the
scale of the imbalance. We determine both the continuous shift and
the rounding rule from a quartic polynomial.

For \(s\le n/2\), write \(r=n-2s\), \(z=r^2\), and set
\[
 B_n(z)=128Q_n\left(\frac{n-\sqrt z}{2}\right).
\]
By symmetry this is a polynomial in \(z\), and by localization every
maximizing \(z\) is \(o(n^2)\). From \eqref{eq:count},
\[
 Q_n(s)=2(s-1)_3(n-s-2)_6+2(n-s-1)_3(s-2)_6.
\]
Thus \(B_n(r^2)\) is the even part in \(r\) of
\[
 \prod_{i=1}^{3}(n-r-2i)\prod_{i=2}^{7}(n+r-2i).
\]
Pairing the factors for \(i=2,3\) leaves
\((n-2-r)((t+r)^2-1)((t+r)^2-9)\), where \(t=n-11\).
Taking the even part gives the factorization
\begin{equation}\label{eq:quartic}
 \begin{aligned}
 B_n(z)&=\bigl((n-4)^2-z\bigr)\bigl((n-6)^2-z\bigr)E_n(z),\\
 E_n(z)&=(n-2)\bigl(t^4-10t^2+9+(6t^2-10)z+z^2\bigr)\\
       &\hspace{1.5em}{}-4tz(t^2-5+z).
 \end{aligned}
\end{equation}
For \(b_j=\coeff{z}{j}B_n(z)\), expanding \eqref{eq:quartic} gives
\begin{align*}
 b_1&=60n^6-2496n^5+41520n^4+O(n^3),\\
 b_2&=-6n^5+120n^4+80n^3+O(n^2),\\
 b_3&=8n^3-156n^2+O(n),\qquad b_4=42-3n.
\end{align*}
In particular,
\[
 B_n''(z)=-12n^5+O(n^4+n^3z+nz^2)
\]
for \(z\ge0\). Choose a sufficiently small fixed \(\delta>0\) so that
\(B_n''<0\) on \([0,\delta n^2]\) for all large \(n\). On substituting
\(z=5n-58+w\) into \(b_1+2b_2z+3b_3z^2+4b_4z^3\), we obtain, uniformly
for bounded \(w\),
\begin{equation}\label{eq:derivative}
 B_n'(5n-58+w)=-12wn^5+(480w+1280)n^4+O(n^3).
\end{equation}
The derivative is positive at \(w=-1\) and negative at \(w=1\).
Strict concavity gives a unique zero \(z_n\) of \(B_n'\) in
\([0,\delta n^2]\), and \eqref{eq:derivative} gives
\(z_n=5n-58+O(n^{-1})\).

As \(s\) increases towards \(n/2\), \(z\) decreases strictly to zero.
Thus \(u_n=(n-\sqrt{z_n})/2\) is the largest real zero of \(Q_n'\)
below \(n/2\). On the interval corresponding to \(0\le z\le\delta n^2\),
\(Q_n\) increases strictly up to \(u_n\) and then decreases strictly.
Since \(n/2-u_n\sim\sqrt{5n}/2\), both adjacent integers are eventually
in this interval. Localization again gives the two-candidate rule.

\subsection{The parity rule}

The possible imbalances range from \(n\bmod 2\) to \(n-4\) in steps
of two. To compare the imbalances \(m-1\) and \(m+1\), consider the
secant slope for real \(m\ge1\) with \(m+1\le\sqrt{\delta}\,n\).
The midpoint of the two squared imbalances is \(a=m^2+1\).
Since \(B_n\) is a quartic, Taylor expansion at \(a\) gives the identity
\begin{equation}\label{eq:slope}
 D_n(m):=\frac{B_n((m+1)^2)-B_n((m-1)^2)}{4m}
 =B_n'(a)+\frac23m^2 B_n'''(a).
\end{equation}
This slope decreases strictly with \(m\). Indeed, it is the average
over \(0\le v\le1\) of
\[
 B_n'\bigl((1-v)(m-1)^2+v(m+1)^2\bigr),
\]
and the argument increases strictly with \(m\) throughout the range
of strict concavity.

Put \(w=m^2-5n+59\), so \(a=5n-58+w\). For bounded \(w\),
\(B_n'''(a)=48n^3+O(n^2)\). The last term of \eqref{eq:slope} is
therefore \(160n^4+O(n^3)\). Adding this to \eqref{eq:derivative}
gives
\[
 D_n(m)=-12wn^5+(480w+1440)n^4+O(n^3).
\]
In particular, \(D_n(m)>0\) at \(w=0\) and \(D_n(m)<0\) at \(w=1\).
Both test points are in range for large \(n\). For consecutive feasible
imbalances the midpoint \(m\) is an integer, so \(w\) is an integer
as well. Strict monotonicity now gives
\[
 \begin{aligned}
 D_n(m)&>0 &&\text{if }m\le\sqrt{5n-59},\\
 D_n(m)&<0 &&\text{if }m>\sqrt{5n-59}
 \end{aligned}
\]
for every such comparison in the specified range.

It follows that the unique best imbalance in this range is the nearest
integer of parity \(n\) to \(\sqrt{5n-59}\). At an exact midpoint the
positive slope selects the larger imbalance. This choice is eventually
feasible and lies strictly below \(\sqrt{\delta}\,n\), while localization
excludes every global maximizer outside the range. This proves
Theorem~\ref{thm:orders}(ii).

\section{Further questions}

The proof gives no explicit threshold for \(n\). It would be interesting
to determine the least order from which the two-component description
holds for each \(h,d\). Even for three claws, the onset of the parity
rule for the polynomial \(Q_n\) and the onset of extremality among all
\(P_6\)-free graphs are separate questions.

A second question concerns \(jK_{1,d}\) for \(j>h+1\). A union of
joins of the form \(\join{s}\) needs at least \(\lceil j/h\rceil\)
components to contain this graph. The merger in Lemma~\ref{lem:merge}
uses the fact that only the coefficient of degree \(h+1\) can be lost
among the degrees under consideration. For larger \(j\), several
coefficients can decrease at once. It remains to determine when the
minimum number of joins suffices for extremality.

\bibliographystyle{plain}
\bibliography{refs}
\end{document}